\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=29mm,top=26mm,bottom=28mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{20,66,86}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdfauthor={Daniel Cahill},pdftitle={Extremal placements of reverse edges in extended biwheels}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\begin{document}
\begin{center}
{\LARGE\bfseries\color{ink} Extremal placements of reverse edges\\[3pt] in extended biwheels\par}
\vspace{8pt}
{\large Daniel Cahill}\par
\vspace{3pt}
{\small 21 December 2026}
\end{center}
\begin{abstract}
We add red reverse edges on disjoint adjacent pairs of rim labels in a bipartite extended biwheel. For each $k$ we count perfect matchings using exactly $k$ red edges. Packing the pairs together simultaneously maximises all these counts, while spacing them as evenly as possible simultaneously minimises them. With at least two red edges, the count for $k=2$ alone determines either extremal placement up to rotation. A formula in terms of consecutive gaps also orders the generating polynomials at every real argument at least $-1$.
\end{abstract}

\section{The placement problem}

Fix $r\ge3$. Give each shore of a bipartite graph the labels $0,1,\ldots,r$.
The two vertices labelled $0$ are hubs, each adjacent to every vertex on the other shore.
On the rim, include $(j,j)$ and $(j,j+1)$ for $1\le j\le r$, with addition cyclic on $1,\ldots,r$.
An ordered pair lists the left label first. Colour these edges blue.

Choose $b$ disjoint pairs of consecutive rim labels, $1\le b\le\lfloor r/2\rfloor$.
For each chosen pair $j,j+1$ add the red edge $(j+1,j)$. Disjointness concerns the
\emph{labels} in the pairs. Index the chosen pairs in cyclic order from $0$ to $b-1$.
Let $a_i$ be the number of unpaired labels between pair $i$ and the next pair. Thus
\[
 a_i\ge0,\qquad \sum_i a_i=L=r-2b,\qquad
 P_a(z)=\sum_{M} z^{\,\#\{\text{red edges in }M\}}=\sum_{k=0}^b c_k(a)z^k ,
\]
where $M$ ranges over perfect matchings. Every such gap vector $a$ specifies a
placement up to the choice of origin. Changing the first pair rotates the vector.

\begin{theorem}\label{main}
Let $p=(L,0,\ldots,0)$ and define
\[
 q_i=\left\lfloor (i+1)L/b\right\rfloor-\left\lfloor iL/b\right\rfloor
 \quad(0\le i<b).
\]
For every placement $a$ and $0\le k\le b$,
\[
 c_k(q)\le c_k(a)\le c_k(p).
\]
For $b\ge2$, equality on either side at $k=2$ forces $a$ to be a cyclic shift
of the corresponding extremiser. Moreover $P_q(z)\le P_a(z)\le P_p(z)$ for every
real $z\ge-1$.
\end{theorem}

The blue graph is the extended biwheel of rank $r+1$ in the notation of Feng
and Zhou~\cite{FZ}. Their count gives the constant term. The starts of the pairs
in $q$ have offsets $\lfloor ir/b\rfloor$. Such maximally even sets and their
energy properties have a substantial literature~\cite{CD,DK,BCL}. The point here
is to express a matching count in terms of the squared sums of consecutive gaps.
This permits the same placement to optimise each coefficient.

\newpage
\section{Counting matchings}

Write $T(g)=g(g+1)/2$. For a nonempty set $S$ of chosen pairs, mark their two
labels each and let $g_1,\ldots,g_s$ be the intervening lengths of unmarked rim,
where $s=|S|$. These lengths include labels belonging to pairs outside $S$.

\begin{lemma}\label{fixed}
The number of matchings whose red edges are exactly those indexed by $S$ is
\[
 1+s+\sum_{\ell=1}^s T(g_\ell).
\]
For $S=\varnothing$ the count is $r^2+2$.
\end{lemma}
\begin{proof}
Identify a matching with a permutation by sending each left label to its matched
right label. If a cycle avoids $0$ and contains $j+1\to j$, the only possible
next step is $j\to j+1$. The disjointness of pairs excludes another reverse step.
The only other nontrivial cycle avoiding $0$ is the entire forward rim.

When $S$ is nonempty, fixing $0$ therefore gives one permutation. If the cycle
through $0$ uses $j+1\to j$, it must be $0\to j+1\to j\to0$. Indeed a rim
predecessor of $j+1$ would have to be $j$, and a rim successor of $j$ would
have to be $j+1$. This gives $s$ choices, with all remaining red edges in
transpositions. Otherwise the nontrivial cycle through $0$ traverses a nonempty
forward interval in one gap. Each such interval determines the permutation,
and a gap of length $g$ contains $T(g)$ intervals.

With no red edges used there are two permutations fixing $0$, and $r$ starts
times $r$ possible lengths for a nontrivial cycle through $0$.
\end{proof}

Define $A_{i,d}(a)=\sum_{j=0}^{d-1}a_{i+j}$, taking subscripts modulo $b$, and put
$E_d(a)=\sum_{i=0}^{b-1} A_{i,d}(a)^2$.
The first two coefficients are $r^2+2$ and $b(2+T(r-2))$.
For $2\le k\le b$, Lemma~\ref{fixed} gives
\begin{equation}\label{count}
 c_k(a)=\binom bk(1+k)+
 \sum_{d=1}^{b-k+1}\binom{b-d-1}{k-2}
 \sum_{i=0}^{b-1}T\big(2(d-1)+A_{i,d}(a)\big).
\end{equation}
Indeed, if pair $i+d$ is the next selected pair after $i$, the $d-1$ intervening
pairs contribute two labels each. The remaining $k-2$ selected pairs can be
chosen among the $b-d-1$ positions on the other arc. This counts each gap of
each selection once, including both gaps when $k=2$.

Since $\sum_i A_{i,d}(a)=dL$, the linear and constant terms in the expansion
of $T$ are independent of $a$. Hence for any second placement $a'$,
\begin{equation}\label{diff}
 c_k(a)-c_k(a')=\frac12\sum_{d=1}^{b-k+1}\binom{b-d-1}{k-2}
 \big(E_d(a)-E_d(a')\big).
\end{equation}

\newpage
\section{Extrema and equality}
\begin{proof}[Proof of Theorem~\ref{main}]
The case $b=1$ is immediate. Suppose $b\ge2$ and fix $1\le d<b$.
Each window sum $x=A_{i,d}(a)$ satisfies $0\le x\le L$, so $x^2\le Lx$.
This gives $E_d(a)\le dL^2=E_d(p)$, as exactly $d$ windows contain the
distinguished position of $p$.

For a fixed sum of integers the minimum sum of squares occurs precisely when
the entries differ by at most one. Transferring one unit from $u$ to $v$ when
$u\ge v+2$ decreases the sum of squares by $2(u-v-1)$. For $q$, telescoping gives
\[
 A_{i,d}(q)=\lfloor(i+d)L/b\rfloor-\lfloor iL/b\rfloor
 \in\{\lfloor dL/b\rfloor,\lceil dL/b\rceil\}.
\]
The floor differences extend periodically, so this also holds across the origin.
Thus $E_d(q)\le E_d(a)$ for every $d$. Equation~\eqref{diff} proves the
coefficient bounds.

For $k=2$ each weight in the sum in~\eqref{diff} is one. Upper equality at
$d=1$ forces every $a_i$ to be $0$ or $L$, giving $p$ up to rotation, including
the trivial case $L=0$. Lower equality forces balance for every window length.
Set $U_i=\sum_{j=0}^{i-1}a_j$ and $e_i=U_i-iL/b$ for $0\le i\le b$.
Applying balance to the interval from $i$ to $j-1$ gives $|e_i-e_j|<1$
for $i<j$, since an integral mean forces all windows to equal it.
Here $e_0=e_b=0$. Choose $h$ with $\delta=e_h=\max_i e_i$. Then
$0\le\delta-e_i<1$, so
\[
 U_i=\lfloor iL/b+\delta\rfloor=U_h+\lfloor(i-h)L/b\rfloor.
\]
Consecutive differences give $a_i=q_{i-h}$.

Finally, summing~\eqref{diff} against $z^k$ and using the binomial theorem gives
\[
 P_a(z)-P_{a'}(z)=\frac{z^2}{2}\sum_{d=1}^{b-1}
 (1+z)^{b-d-1}\big(E_d(a)-E_d(a')\big).
\]
All multipliers are nonnegative for $z\ge-1$, including the constant power at
$z=-1$. This proves the last assertion.
\end{proof}

\noindent\textbf{Example.} For $r=9$ and $b=3$, formula~\eqref{count} gives
$P_q(z)=83+90z+42z^2+7z^3$ and $P_p(z)=83+90z+48z^2+10z^3$.
Thus the total number of matchings ranges from $222$ to $231$.


\begingroup\small
\begin{thebibliography}{9}\setlength{\itemsep}{2pt}
\bibitem{BCL} N. Bushaw, B. Cody and C. Leffler. Sets of vertices with extremal energy.
\arxiv{2407.18785}.
\bibitem{CD} J. Clough and J. Douthett. Maximally even sets.
\emph{Journal of Music Theory} \textbf{35} (1991), 93--173.
\bibitem{DK} J. Douthett and R. Krantz. \href{https://doi.org/10.1007/s10878-006-9041-5}{Maximally even sets and configurations: common threads in mathematics, physics, and music}.
\emph{Journal of Combinatorial Optimization} \textbf{14} (2007), 385--410.
\bibitem{FZ} X. Feng and J. Zhou. The biwheel conjecture for braces. \arxiv{2610.12955}.
\end{thebibliography}
\endgroup
\end{document}